\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1
\pdftrailerid{}
\documentclass[10pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=13pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[scaled=.91]{helvet}

\DeclareMathAlphabet{\mathtt}{OT1}{lmtt}{m}{n}
\usepackage{xcolor,graphicx,booktabs,microtype,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{142F42}
\definecolor{sea}{HTML}{00645D}
\definecolor{slate}{HTML}{425C69}
\usepackage[pdfencoding=auto,bookmarksnumbered=true,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
pdftitle={VC dimension and trace growth of regular polygons},
pdfauthor={Joshua Wicoff}]{hyperref}
\graphicspath{{figures/}}
\titleformat{\section}{\color{ink}\large\bfseries}{\textcolor{sea}{\thesection}}{.7em}{}
\titleformat{\subsection}{\color{ink}\normalsize\bfseries}{\textcolor{sea}{\thesubsection}}{.65em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .5ex minus .5ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .4ex minus .4ex}{.6ex}
\newtheoremstyle{articlethm}{6pt plus 1pt}{5pt plus 1pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{articlethm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\Hk}{\mathcal H_k}
\newcommand{\VC}{\operatorname{VC}}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\Rr}{\operatorname{Re}}
\newcommand{\Ii}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ep}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\bc}[2]{\tbinom{#1}{#2}}
\newcommand{\file}[1]{\texttt{\small #1}}
\newcommand{\uu}{\mathbf u}
\newcommand{\fin}{\unskip\nobreak\hfill\penalty50\hskip.7em\hbox{}\nobreak\hfill\(\square\)}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{sea}\bfseries PREPRINT 1.0 \hfill 26 DECEMBER 2026}\par
\vspace{7pt}
\noindent{\fontsize{21}{25}\selectfont\color{ink}\bfseries VC dimension and trace growth\\of regular polygons\par}
\vspace{6pt}
\noindent{\sffamily\small \href{https://orcid.org/0009-0004-8884-2305}{Joshua Wicoff}, Independent Researcher\\
Research directed by the author. Mathematical analysis, code and writing by OpenAI GPT models.}\par
\vspace{7pt}
\begingroup\normalsize
\noindent\textbf{Abstract.}
The VC dimension of the family of all similar copies of a regular $k$-gon is at most nine, independently of $k$. The key fact is that four generic points lie on the boundaries of at most four such copies. We count regions in the space of similarities and show that the maximal number of traces on $m$ points is
$\binom m4(4-12/k+O(k^{-2}+m^{-1}))$, uniformly in $k$ and $m$.
For the lower bound we interpolate at roots of unity and separate placements by a bounded number of additional sites. Allowing two changes of label within one cluster recovers half the loss from repeated roots. The dimensions for equilateral triangles and squares are six and seven, respectively.\par
\endgroup
\section{Results}
Let $\Hk$ be the family of filled regular convex $k$-gons in the plane, with arbitrary translation, rotation and positive scale. Write
\[
  \pi_k(m)=\max_{|P|=m}\big|\{P\cap H:H\in\Hk\}\big|.
\]
A sample $P$ is shattered if all its subsets occur. The VC dimension is the supremum of the sizes of shattered samples. We fix \emph{one integer $k$ for all labels on $P$}. This is the uniform boundedness question posed by Tassle~\cite{mo}.

\begin{theorem}\label{th:vc}
For every $k\ge3$, $\VC(\Hk)\le9$. More precisely,
\[
 \VC(\mathcal H_3)=6,\qquad \VC(\mathcal H_4)=7,\qquad
 7\le\VC(\Hk)\le9\quad(k\ge5).
\]
For $k\ge4$ and every $m$,
\begin{equation}\label{eq:upper}
 \pi_k(m)\le 4\binom m4+
 \min\left\{1+m+\binom m2+\binom m3,\ 2m(m-1)+2\right\}.
\end{equation}
\end{theorem}
At ten sites the first bound gives $1{,}016<2^{10}$. Section~\ref{sec:arr} proves the bound of nine without computation. The lower bounds use finite certificates in Section~\ref{sec:small}. Whether any fixed $k$ admits eight shattered sites remains open here.

\begin{theorem}\label{th:growth}
For $k\ge3$ and $m\ge4$, with an absolute implied constant,
\begin{equation}\label{eq:growth}
 R_k(m):=\frac{\pi_k(m)}{\binom m4}
 =4-\frac{12}{k}+O\!\left(\frac{1}{k^2}+\frac{1}{m}\right).
\end{equation}
For fixed $k$, $R_k(m)$ tends to a limit $d_k$ with $3/32\le d_k<4$.
For $k\ge5$ it satisfies
\[
 \frac{4(k-2)(k-3)}{(k-1)^2}\le d_k\le4-\frac{12}{k+6534}.
\]
\end{theorem}

In particular $R_k(m)\to4$ whenever both parameters grow. To read off the first correction from~\eqref{eq:growth}, take $k\to\infty$ and $m/k\to\infty$. Then $k(R_k(m)-4)\to-12$. For comparable $m,k$ the error estimate alone does not resolve this term. Appendix~\ref{sec:arc} treats the opposite regime of sufficiently large $k/m$.

\sub{Background}
Positive homothets of a fixed planar convex body have VC dimension at most three~\cite{nt}. Allowing rotation introduces a fourth real parameter. Goldberg and Jerrum's polynomial-test bound~\cite{gj} gives $8\log_2(16\mathrm e k)$ here, using $k$ tests of joint degree two. For fixed $k$, the density theorem of Aschenbrenner et al.~\cite{ad} gives $O_k(m^4)$. Both estimates allow dependence on $k$.

Chan and Hair~\cite{ch} parametrize placements on three assigned sides by a segment and bound the number of four-point placements in a general-position convex $n$-gon by $O(n\log^2 n)$. Matschke~\cite{ma} studies triangle paths and their ends at corners in the inscription problem. Here regularity restricts both the number of components and the possible changes of side. After dividing out rotations the four-site bound is constant. The lower bound requires a further step because different regions can induce the same subset.

\sub{Changing the number of sides}
The union over $k$ has infinite VC dimension. Take the unit points of angles $2\pi/4^i$, $1\le i\le m$. For desired inclusion bits $b_i$ put
\[
 k=4^m+\sum_{i=1}^m 2b_i4^{i-1},\qquad
 r=\cos\!\left(\frac{2\pi\cdot11}{60\cdot4^m}\right).
\]
Use center zero, apothem $r$ and one outward normal at angle zero. The fractional part of $k/4^i$ belongs to $[0,1/6)$ or $[1/2,2/3)$ according as $b_i=0$ or $1$. Since $4^m\le k<5\cdot4^m/3$, the distance in angle to the nearest normal is below $2\pi/(6\cdot4^m)$ in the first case and above $2\pi/(5\cdot4^m)$ in the second. The maximum support is the cosine of this distance, so precisely the ones are included, strictly.

\section{Counting traces by boundary contacts}\label{sec:arr}
On a finite sample a small concentric expansion of a closed polygon makes every included site interior while preserving all exclusions. For open polygons use a contraction. Thus the two conventions give the same traces, all realizable strictly. One witness per trace survives a common small perturbation of the sample.

Put $s=\pi/k$ and take $K$ centered at zero with apothem one and unit outward normals $e^{2\ii js}$, $0\le j<k$. Use inverse similarities $z\mapsto wz+t$ into $K$. A reflection gives no additional ranges by symmetry. Set
\[
 X=\{(w,t)\in\CC^2:w\ne0\}/C_k,\qquad
 S_p=\{[w,t]\in X:wp+t\in\partial K\},
\]
where $C_k$ multiplies both coordinates by the same $k$th root of unity. Its action is free. On the boundary, a contact on the side of normal $\nu$ gives one row
$\Rr(\bar\nu(wp+t))=1$ in four real variables. A contact at a vertex gives two rows.

\sub{Genericity and rank}
Exclude collinear triples, angles between distinct sample chords that are multiples of $s$ modulo $\pi$, and placements with five or more active rows. These conditions exclude a null set. For the last one, prescribe the sides or vertices occupied by contacting images. At most $2m-5$ image coordinates remain free. Pulling back by a similarity adds four parameters. Covering the smooth parametrization by countably many compact patches away from $w=0$ gives a null image. There are only finitely many assignments.

At any placement the active rows are independent. Otherwise at least two sites are involved, since the normals at a single vertex are independent. Move along a nonzero common null direction, constraining just the contacting images to stay in $K$. Allow $w=0$ temporarily. The permitted interval contains a neighborhood of the initial point and is compact, since two distinct sites with bounded images bound both parameters. At most one endpoint has $w=0$. At the other endpoint a further side becomes active. The dependence persists. Iteration gives five rows, a contradiction.

\sub{The region recurrence}
Active excesses (left side minus one) extend to local coordinates. For two excesses $u,v$ at a corner, replace them by $\max(u,v)$ and $u-v$, an invertible piecewise linear change. All the site boundaries through the placement are now coordinate hyperplanes with globally distinguished signs. These charts descend locally to $X$.

Let $b(Y)$ count connected components. On a generic sample $P$ we have
\begin{equation}\label{eq:rec}
 |\{P\cap H:H\in\Hk\}|
 \le \sum_{\substack{J\subseteq P\\|J|\le4}}
 b\left(\bigcap_{p\in J} S_p\right),\qquad \bigcap_{\varnothing} S_p=X .
\end{equation}
Indeed each chamber has a constant label. Add boundaries in order. In an old chamber each connected piece of the new boundary has at most one neighboring chamber on each side, by local constancy in the charts. The adjacency graph across these pieces is connected. Otherwise the chambers of each graph component together with the intervening pieces would separate the old chamber into disjoint open sets. Thus each piece adds at most one chamber. Recurse on the added boundary with the earlier cuts, peeling off the last index each time. Finiteness follows from the finite linear decomposition before quotienting. The ambient space and every single boundary are connected. Two-site intersections before quotienting correspond to ordered distinct pairs on $\partial K$, also connected.

\subsection{Three sites}
Lift the side indices along the counterclockwise boundary, choosing either incident side at a vertex. A directed gap is the number of side steps along the indicated arc. For a shared side the short arc has gap zero and the complementary arc has gap $k$. The gaps around a triple sum to $k$. A gap $d$ opposite a triangle angle contains at least $d-1$ whole sides. Each subtends at least $s$ at the observer, by the inscribed-angle theorem and the observer's position in the circumdisk on the inner side of that edge. The angles add in boundary order by convexity. In particular an angle below $s$ forces the opposite gap to be at most one.

\begin{lemma}\label{lem:triple}
A generic triple intersection has at most one component for $k\ge4$ and at most two for $k=3$. If all angles exceed $s$, it is a cycle of three segments. On this cycle each directed gap varies by at most one.
\end{lemma}
\begin{proof}
Call a placement with one of the three sites at a vertex an \emph{anchor}. Count first those anchored at $A$. Work modulo rotations. Put the vertex at $1$ on the unit circle, rescaling $K$ for this calculation only. Number vertices counterclockwise from zero. The rays to vertices $1,\ldots,k-1$ have directions $\pi/2+js$.

Write $y=\angle BAC/s$, with $A,B,C$ in counterclockwise order. In ray coordinates the directions to $B,C$ have indices $x,x+y$. The distance $L(x)$ along a ray to the opposite chain is given by the sine rule,
\[
 L(x)=\frac{2\sin(js)\sin((j+1)s)}{\sin((2j+1-x)s)}
 \quad(j\le x\le j+1,\ 1\le j\le k-2).
\]
To place the triangle, match $AC/AB$ to $L(x+y)/L(x)$ on $[1,k-1-y]$. At the first endpoint this ratio can increase to infinity by shortening $AB$ on the incident side. At the last it can decrease to zero by shortening $AC$. Each match determines the placement.

\begin{figure}[ht]
\centering\includegraphics[width=.95\linewidth]{triangle.pdf}
\caption{A triangle with $A$ at a vertex (left) and the ratio $L(x+y)/L(x)$ for $k=9$, $y=0.6$ (right). On each rising interval $B$ and $C$ lie on the same side. The dashed line shows a possible target ratio.}
\end{figure}

There are no matches if $y>k-2$ and exactly one if $1<y<k-2$. Indeed, away from the breakpoints set $j=\lfloor x\rfloor$, $l=\lfloor x+y\rfloor$. The logarithmic derivative divided by $s$ is
\[
 \cot((2l+1-x-y)s)-\cot((2j+1-x)s).
\]
This is negative because $2(l-j)>y$ and the arguments lie in $(0,\pi)$.

For $0<y<1$ the same expression is negative except when $l=j$. On each rising piece $j\le x\le j+1-y$, the range is
\[
 \left[\frac{\sin((j+1)s)}{\sin((j+1-y)s)},\
        \frac{\sin((j+y)s)}{\sin(js)}\right].
\]
The next range lies strictly below this one by strict log concavity of sine. Hence a horizontal line meets at most one rising piece. Including the endpoint extensions, the ratio starts above the target and ends below it. There can be at most three matches, and multiple matches require one with $B,C$ on the same side. A breakpoint match at another vertex is generically excluded by five incidences.

In a shared-side match, \emph{both} other angles exceed $s$. Each sees a boundary arc from $A$ containing a whole side, because the shared side cannot be incident at $A$. Use the preceding angle estimate and genericity. This limits the total over all three choices of anchor.

Fixing one side per site gives a bounded segment before removing $w=0$. Boundedness follows by tracking two distinct sites. At each anchor exactly two segments join, since the two incident sides give the two rays of the equation $\max(u,v)=0$ in the local coordinates above. Thus the only possible open ends arise at $w=0$. All these statements hold in the cyclic quotient.

\sub{Open ends}
At a collapse all images meet at a corner. Collapse to a side interior would require collinearity. On the two incident rays there are two sites on one ray and one on the other. Call an angle \emph{large} if it exceeds the wedge angle $\beta=(k-2)s$. The nearer site of the pair has a large angle by the exterior angle theorem. Conversely, if that angle is larger, either choice of the farther partner yields a unique shrinking ray of placements. Normalize the distance from the nearer site to the singleton to one. If the nearer site's angle is $\gamma>\beta$, the two distances to the apex are $\sin(\gamma-\beta)/\sin\beta$ and $\sin\gamma/\sin\beta$, respectively, by the sine rule. The prescribed length ratio places the farther site. Orientation fixes the ray receiving the pair, and shrinking at the apex gives one end. Each large angle gives two ends. They are distinct even when their collapsed maps agree.

No open path is anchor-free. A straight segment with $w=0$ at both ends would have $w=0$ throughout. Every cycle uses at least three anchors. Indeed, during one circuit the net side increments of the three sites must be equal modulo $k$. One move is impossible. Two moves would require the same site to reverse immediately. Along a nonconstant segment the same extra side equation cannot hold at both ends without holding identically, contradicting independence.

\sub{Counting components}
Without a large angle there are at most five anchors. Two angles below $s$ would force a large third angle. Thus at most one site can contribute three anchors and the others contribute at most one each. There are no ends, so at most one cycle.

If $k\ge4$ and there is a large angle, it is unique and cannot anchor. The other two sum to less than $2s$. At least one anchors at most once, by the shared-side observation. A cycle would have net shifts zero modulo $k$, so that site could not move. The one remaining site has at most three moves, fewer than $k$. It would have to reverse immediately somewhere. Hence the two ends give just one path.

For $k=3$ one large angle leaves two small ones with at most one anchor each. Two large angles give four ends and at most three anchors in all. Each path uses an anchor, so there is no room for another cycle.

If all angles exceed $s$, each is below $(k-2)s$ and anchors exactly once. The three moves must all be in the same direction to give a common shift. Each directed gap changes once up and once down, by one step. Gaps are lifted along the boundary in site order, so a move into or out of a shared edge also changes the gap by just one. \end{proof}

\subsection{Four sites}\label{sec:four}
For a generic quadruple $Q$ let $q(Q)$ be its number of simultaneous boundary placements in $X$.
\begin{lemma}\label{lem:four}
For every $k\ge3$ we have $q(Q)\le4$.
\end{lemma}
\begin{proof}
Suppose placements exist. The sites are in strictly convex position and their contacts are in side interiors. In counterclockwise order $A,B,C,D$, let $a,b,c,d$ be the successive nonnegative gaps of sum $k$. With $A$ on side zero, the lifted indices of $B,C,D$ are $a,a+b,a+b+c$, allowing the last index to be $k$. Rank four gives at most one placement per tuple. Two zero gaps would force collinearity or two chords with directions differing by a multiple of $2s$ modulo $\pi$.

\sub{Uniqueness for a given zero gap}
Suppose $a=0$. Normalize $A=(0,0)$ and $B=(1,0)$ with the polygon above the base. The center is $(t,r)$ with apothem $r$. For $P=(x,y)$ above the base, the remaining inequalities are $r\ge F_P(t)$, where
\begin{equation}\label{eq:slopes}
 F_P(t)=\max_{1\le j<k}
 \left((x-t)\cot(js)-\frac{y\cos(2js)}{1-\cos(2js)}\right).
\end{equation}
The slopes $-\cot(js)$ increase strictly with $j$ and have modulus at most $\cot s$. At $r=F_C(t)$ both base endpoints $t\pm r\tan s$ are therefore nondecreasing. Between any two feasible roots of $F_C-F_D$ the base still covers $[0,1]$, forcing $r>0$. Every intervening root is consequently feasible. By genericity there is no corner or second tie, so the active indices satisfy $j_C<j_D$ by boundary order. Every feasible root is a strict downward crossing. Continuity excludes two such roots. The same holds for each specified zero. For $k=3$ a zero is unavoidable, which proves the lemma in that case.

\sub{A short merged gap}
On projecting to a triple, two successive gaps merge. If \emph{any} merged gap, say $c+d$, is always at most one, it equals one throughout. Each placement has $c=0$ or $d=0$, giving at most two placements. In the rest of the proof every merged gap exceeds one somewhere.

\sub{A single gap with range at least two}
After cyclic relabeling take that gap to be $b$. Apply Lemma~\ref{lem:triple} to $ABC$ and $BCD$, with gaps $(a,b,c+d)$ and $(b,c,d+a)$. Each has an angle below $s$, so a fixed opposite gap is always at most one. It cannot be $b$ or a merged gap. Thus $a,c\le1$ throughout. Removing at most two placements with $a=0$ or $c=0$ leaves $a=c=1$.

Each directed chord $AB,CD$ is then a positive combination of two successive side tangents. Its direction lies strictly between them. Thus the directed angle from $AB$ to $CD$ differs from $2s(1+b)$ by less than $2s$ modulo $2\pi$. This restricts $b$ to an open interval of length two modulo $k$, allowing at most two residues. Since $0\le b\le k-2$, at most two tuples remain.

\sub{All single gaps of range at most one}
If $a+b$ varies by two, so does $c+d$. The triples $ABC$ and $CDA$ now force one member of each pair $(a,b),(c,d)$ to be always at most one. Removing at most two zero placements fixes these two members at one. The two others sum to $k-2$ and vary by at most one, leaving at most two choices. Cyclic relabeling covers both diagonals.

Otherwise all coordinates of $(a,a+b,a+b+c)$ and all their pairwise differences have range at most one. Incomparable triples in coordinatewise order would make some difference vary by two. A chain in this three-dimensional binary box has length at most four.
\end{proof}

\begin{figure}[ht]
\centering\includegraphics[width=.98\linewidth]{four.pdf}
\caption{Four heptagons through the same four sites, with their successive side gaps. The extra step occurs in a different gap in each placement. Section~\ref{sec:roots} constructs these configurations.}
\label{fig:four}
\end{figure}

\subsection{Finite trace bounds}
For $k\ge4$, the recurrence~\eqref{eq:rec} gives at most
\begin{equation}\label{eq:count}
 1+m+\binom m2+\binom m3+\sum_{|Q|=4}q(Q)
\end{equation}
traces. For $k=3$ double the triple term. Lemma~\ref{lem:four} proves the first bound in~\eqref{eq:upper}. Any shattered sample must be in convex position, since no site in the convex hull of the others can be omitted alone. Each violated half-plane cuts one consecutive block of hull vertices. Three sides therefore cannot remove five isolated alternating vertices of a decagon. This completes the bound of nine for all $k$.

For $k\ge4$ we can also replace the cubic remainder by a quadratic one.
\sub{A saving from small angles}
Fix a generic sample attaining $\pi_k(m)$. For each ordered pair $A,B$ let $r_{AB}$ count rays from $A$ to other sites in the open arc of width $s$ counterclockwise from $AB$. The total $\sum r_{AB}$ counts all sample triangle angles below $s$.

For a given quadruple $Q$, let $f(Q)$ count apex sites from which the other three directions fit in an arc of width less than $s$. Each such apex has a unique first ray, so
\[
    \sum_{A\ne B}\binom{r_{AB}}2=\sum_Q f(Q).
\]
If $Q$ is convex, at most two of its angles can be this small since $3s\le\pi$. With any such angle, the two opposite gaps through the middle site have sum at most one by the opposite-arc estimate. One of two pairs shares a side, giving $q\le2$ by the short merged gap case of Lemma~\ref{lem:four}. For a nonconvex quadruple $q=0$ and the interior point cannot be such an apex. Therefore
\[
              f(Q)+{\bf1}_{q(Q)=0}\ \le\ 4-q(Q).
\]

\sub{Counting uncut circles}
Number the sites in the order used in the region recurrence. For each triple, only boundaries with indices smaller than all three indices cut its curve in the recurrence. Write $h$ for the number of resulting cut points. The sum of all $h$ is $\sum_Qq(Q)$, since a quadruple occurs when the earliest site cuts the last three. The number of pieces of a path is $h+1$. For a circle it is $\max(1,h)$.

For $k\ge4$, count one extra piece above $h$ for every triple having an angle below $s$. Every remaining triple has a circle. An uncut circle on such a triple either uses site 1, giving at most $\binom{m-1}2$ exceptions, or gives a distinct zero-placement quadruple by adjoining site 1. For $m\ge2$ the recurrence therefore gives
\[
 \pi_k(m)\le 1+m+\binom m2+\binom{m-1}2+
 \sum_{A\ne B}r_{AB}+\sum_Q\big(q(Q)+{\bf1}_{q(Q)=0}\big).
\]
Use $r\le1+\binom r2$ and the saving above to obtain the second bound in~\eqref{eq:upper}. The cases $m<2$ are immediate.

\section{Contact density and the upper estimate}\label{sec:density}
For $m\ge4$, maximize over generic samples of size $m$ and put
\[
 D_k(m)=\max\frac{1}{\binom m4}\sum_{|Q|=4}q(Q),\qquad
 d_k=\lim_{m\to\infty}D_k(m).
\]
The finite set of possible counts has a maximum. A uniform subsample preserves the mean in expectation, so $D_k(m)$ is nonincreasing. The count~\eqref{eq:count}, allowing two components per triple, gives
\[
 \pi_k(m)\le 1+m+\bc m2+2\bc m3+D_k(m)\bc m4 .
\]

\sub{Turning placements into different labels}
Fix a maximizing $L$-site sample with $L\ge4$. For each pair of different placements of the same quadruple, choose a point in the interior of their symmetric difference off every candidate boundary. Such points exist because the quotient identifies exactly the maps with the same polygon. Call these $M$ points \emph{probes}. Their number here may depend on both $k$ and $L$.

Replace each base point by $r=\lfloor(m-M)/L\rfloor$ points in a tiny line segment transverse to all relevant sides. At each placement, impose the four support equalities at auxiliary points, one in an arbitrary interior gap of each corresponding cluster. Solving the perturbed nonsingular linear system gives a nearby map. The projection order in each cluster persists, so the cuts are strict. All other clusters remain monochromatic and the probe labels persist. The mixed clusters identify the quadruple, the probes identify its placement and the changes within the clusters identify the gaps. Extra unused sites can be added freely. Thus, for $r\ge2$,
\[
 \pi_k(m)\ge D_k(L)\bc L4(r-1)^4 .
\]
For fixed $k,L$ let $m\to\infty$. This gives $\liminf_m R_k(m)\ge D_k(L)(L)_4/L^4$, where $(L)_4=L(L-1)(L-2)(L-3)$. Sending $L$ to infinity and using the upper bound proves convergence. Keeping the inequality for each $L$ and using $D_k(L)\le4$ gives
\[
 \lim_{m\to\infty}\frac{\pi_k(m)}{\bc m4}=d_k,\qquad
 0\le D_k(L)-d_k\le 4\left(1-\frac{(L)_4}{L^4}\right)\le\frac{24}{L}.
\]
The last inequality bounds the probability of a repetition in four independent draws by $6/L$. Although $M$ need not be uniform, the resulting bound holds for every $k,L$. Applying it at $L=m$ in the upper estimate gives $R_k(m)\le d_k+O(1/m)$ with an absolute constant.

\sub{A uniform lower bound for all $k$}
Take two points in one open side and one in each of two other open sides. At the identity the difference of the first two equations fixes infinitesimal rotation. The three distinct normals are affinely independent, fixing translation and scale. Split each point into $\lfloor m/4\rfloor$ sites. Including gaps beyond either end gives $(\lfloor m/4\rfloor+1)^4$ labels. Thus $d_k\ge3/32$ and the growth is uniformly $\Theta(m^4)$.
\subsection{The loss from repeated side indices}\label{sec:upper}
Call a triangle \emph{wide} if all its angles exceed $5s$. For an ordered pair $C,D$ and a third site $A$ making a wide triangle, record the minimum counterclockwise step from the side of $D$ to that of $A$ realized on the three-contact segments.

Consider a forward chord joining two side interiors. For different sides its direction differs by less than $s$ from the mean of the lifted normal angles plus $\pi/2$. Indeed the chord is a convex combination of the four vertex differences. The vertex angles differ from the corresponding normal angles by $\pm s$. By the circumcircle formula the nonzero differences have directions in the closed sector of that half-width, with the combination strictly inside. For a shared side the chord is exactly tangential modulo $\pi$. Subtracting the estimates for $CD$ and $CA$ shows that the angle from $CD$ to $CA$ differs from the step count times $s$ by at most $2s$ modulo $\pi$. A shared edge forces an angle within $2s$ of $0$ or $\pi$, impossible in a wide triangle. By Lemma~\ref{lem:triple} the recorded index lies in $\{1,\ldots,k-1\}$ and all realized counts are that value or one more. 

For a quadruple count a coincidence for each ordered $C,D$ for which the remaining sites $A,B$ both give wide triangles and have equal indices. Then $ABC$ is not wide, since $CA,CB$ differ by at most $5s$ modulo $\pi$. There are at most three coincidences. If three triples are wide, the unique other triple determines $D$. With just two wide triples the common pair has two orders.

Given such a coincidence, in any placement $A,B$ must occupy equal or consecutive sides, by counting forward from $D$. Neither $C$ nor $D$ can intervene on this short arc, since neither can share with either. Also $ABD$ is not wide, by the chord estimate. Thus at most two coincidences remain. A shared $AB$ gives at most one placement. Otherwise both indices from $D$ to $A,B$ are fixed by their order, leaving at most two choices for the step to $C$ by the wide triple $CDA$. Hence $q\le3$. It is even because the fourth site's continuous maximum excess changes sign at every zero along a wide triple's circle, by rank four. Consequently $q\le2$, and $4-q$ covers all coincidences, including when $q=0$.

\sub{Thin triples and averaging}
Additionally, if three sites lie in one angular bin of width $s$ from a specified fourth, at least three triangles fail to be wide. No coincidence is counted. Here $q\le2$. In convex position the outer two of the three span a merged gap at most one through the middle site. This forces a zero gap in one of two positions. In nonconvex position $q=0$.

For fixed $k$ take generic samples attaining $D_k(m)$, passing to a subsequence as $m\to\infty$ for all frequencies. Sampling independently with replacement changes four-site probabilities by at most $6/m$, so repeated sites may be treated arbitrarily. Write $t$ for the wide-triple probability. Conditional on $C,D$, the sum of squares of the index masses is at least the squared total mass divided by $k$. Averaging and using Jensen's inequality gives at least $12t^2/k$ coincidences per quadruple, from the twelve ordered choices.

Partition the directions into $2k$ half-open bins of width $s$. Let $p$ be the probability that, at the first site of a random ordered quadruple, the other three sites lie in a common bin. We charge two only for this single apex, even if others also qualify. Two rays within $5s$ are at most five bins apart. This event has probability at most 11 times the same-bin probability by Cauchy--Schwarz on shifted mass vectors. The latter is at most $\sqrt p$ by $\sum u_j^2\le(\sum u_j^3)^{1/2}$ for bin masses, then averaging. Thus $1-t\le33\sqrt p$. The bin event and the coincidence event are disjoint. Minimizing the resulting quadratic gives
\[
 4-d_k\ge\frac{12t^2}{k}+\frac{2(1-t)^2}{33^2}\ge\frac{12}{k+6534}.
\]

\clearpage
\section{Interpolation on roots of unity}\label{sec:roots}
For the uniform lower bound we need many quadruples attaining the bound of Lemma~\ref{lem:four}, and an efficient way to distinguish their placements. We first construct four placements explicitly. The limiting case in which two contacts coincide will also be useful.
Let $k\ge5$, $\ep=1/k$, $h=1-\ep$, $s=\pi\ep$. Take as base sites the $(k-1)$st roots of unity. For four real nodes $x_1<\cdots<x_4\le x_1+2\pi$ interpolate
\begin{equation}\label{eq:interpol}
 G(x)=U\exp(\ii\ep x)+V\exp(-\ii h x),\qquad
 R(x)=\Rr G(x),\qquad R(x_j)=1 .
 \end{equation}
Here $U,V$ are complex. A lift of a root is any argument $x$ of that root. We also use span $2\pi$ to place three roots with one at a vertex.

\begin{lemma}\label{lem:roots}
The four equations~\eqref{eq:interpol} are nonsingular. If the nodes lift four distinct base sites, the map $z\mapsto Uz+V$ puts them in side interiors of $K$. The four cyclic cuts of their arguments yield four distinct placements. At full span, if the nodes lift three base sites, the repeated site goes to a vertex and the other two to side interiors. There is no further base contact in either case.
\end{lemma}
\begin{proof}
\sub{The zero count}
Any nonzero function $R$ of this form has at most three distinct zeros in a closed interval of length $2\pi$. If $h|V|\le\ep|U|$, the argument of $G$ increases by $2s$ in one turn. With $z=(V/U)\exp(-\ii x)$, its derivative is
\[
 \ep-\Rr\frac{z}{1+z}\ \ge\ \ep-\frac{|z|}{1+|z|}\ \ge\ 0 ,
\]
with equality only at isolated points. Thus $R$ has at most one zero in this case, since $2s<\pi$. Otherwise $G'$ has dominant negative frequency. Its argument is $-hx$ plus a constant and the argument of $1+q\exp(\ii x)$ with $|q|<1$. The latter derivative is at most $|q|/(1+|q|)<1/2$. Thus the argument decreases strictly by $2\pi h$, and $R'$ has at most two zeros. Apply Rolle's theorem.

This proves invertibility in~\eqref{eq:interpol}, since the four real trigonometric functions are independent. The interpolant must satisfy $h|V|<\ep|U|$. Strict reverse inequality contradicts the three intervening zeros of $R'$. For equality, factoring the difference of two equal-modulus exponentials in $G'$ makes $R'$ a product of sinusoids of frequencies $1/2$ and $(h-\ep)/2$. Each has at most one zero in the open span.

\sub{The maximizing side}
$R'$ belongs to the same space. Its three intervening zeros leave none at the nodes. The derivative signs there are $+,-,+,-$ by continuity on the connected space of nodes. To see the signs near zero, coalesce all four nodes. Divided differences tend to the system $R(0)=1$, $R'(0)=R''(0)=R'''(0)=0$, nonsingular by the Vandermonde determinant of the four distinct frequencies. The differential equation $(\partial^2+\ep^2)(\partial^2+h^2)R=0$ gives limiting fourth derivative $-\ep^2h^2$. The ordinary four-node interpolation remainder gives $R-1>0$ between the first two nearby nodes.

No further derivative zero occurs up to $x_1+2\pi$ or back to $x_4-2\pi$. Thus $R(x_1+2\pi),R(x_4-2\pi)\le1$. Since $G(x+2\pi)=\exp(2\ii s)G(x)$, this gives $\Ii G(x_1)\ge-\tan s$ and $\Ii G(x_4)\le\tan s$, both strict below full span. The increasing argument advances by only $2s<\pi$ in a turn. At the nodes the real parts are positive, so their arguments lie on the same branch and belong to $[-s,s]$ modulo $2\pi$. This sector pulls back to a full turn of $x$. At full span $\Ii G(x_1)=-\tan s$ and $\Ii G(x_4)=\tan s$.

For $z=\exp(\ii x)$ one has $G(x)=\exp(-\ii hx)(Uz+V)$. At a root, $hx$ is a grid normal angle, since $h\cdot2\pi/(k-1)=2s$. Thus, on these lifts in the sector, $R(x)$ is exactly the maximum projection of $Uz+V$ on the grid normals. Each root has such a lift. At strict span the four contacts are interior. At full span the two endpoint normals are adjacent and the repeated site is their common vertex. In either case a fifth zero of $R-1$ on the turn would force four zeros of $R'$. The signs on the intervening arcs alternate, with $R-1>0$ between the first two nodes.

For four distinct roots, start with the arguments in $[0,2\pi)$, add $2\pi$ to the first $j$ and sort, for $j=0,1,2,3$. Along a lift each step between consecutive $(k-1)$st roots advances the normal index by one. Closing the cycle requires one extra step, in the gap across the cut, since there are $k-1$ roots and $k$ sides. Thus the four gap tuples are different (Figure~\ref{fig:four}).
\end{proof}

\clearpage
\section{From placements to distinct traces}\label{sec:lower}
\subsection{Separating the four cuts}\label{sec:probes}
\begin{lemma}\label{lem:probes}
An absolute number of additional sites suffices to distinguish the four placements of Lemma~\ref{lem:roots} for each quadruple of roots. The same sites work for all quadruples at a given $k$.
\end{lemma}
\begin{proof}
We need only separate different cuts of the \emph{same} quadruple. We prove the assertion for all sufficiently large $k$. For the finitely many exceptions choose a separate point in the interior of the symmetric difference for each required pair, as in Section~\ref{sec:density}.

Take the original four arguments in $[0,2\pi)$. Cut $j$ adds $2\pi$ to the first $j$ and sorts, $0\le j\le3$. Write
\[
 U=1+\ep^2 A+\ii\ep B,\qquad V=\ep^2(C+\ii D).
\]
The bound $h|V|<\ep|U|$ and any contact give $|U|\le\sec s/(1-\ep/h)$. Thus $V=O(\ep)$ and $U=1+O(\ep)$ by~\eqref{eq:interpol} and the sector condition, so $B=O(1)$. The scaled function $(R-1)/\ep^2$ is
\begin{equation}\label{eq:scaled}
 A\cos(\ep x)-B\frac{\sin(\ep x)}{\ep}+C\cos(hx)+D\sin(hx)
        -\frac{1-\cos(\ep x)}{\ep^2}.
 \end{equation}

\sub{Bounded limits}
Pass to a subsequence as $k\to\infty$, with all nodes converging. For convergent coefficients, the expression in~\eqref{eq:scaled} tends smoothly on bounded intervals to
$F(x)=A-Bx+C\cos x+D\sin x-x^2/2$.
If $r$ nodes coalesce, applying Rolle before taking limits gives a zero of multiplicity at least $r$, including at an endpoint. Since $\Ii G(x)/\ep\to x+B$ and $|\Ii G|\le\tan s$ at contacts, the limiting nodes lie in $[-\pi-B,\pi-B]$.

Choose a probe of radius $1+\lambda\ep^2$ and angle $t$ nearest $\phi$ subject to $kt=\alpha\bmod 2\pi$. Its maximum excess divided by $\ep^2$ tends to
\begin{equation}\label{eq:probe}
 \lambda+A+B^2/2+C\cos\phi+D\sin\phi
       -\tfrac12\dist(\alpha+B,2\pi\ZZ)^2 .
 \end{equation}
Indeed the transformed radius gives the first five terms by expansion, and its argument is $t+\ep B+O(\ep^2)$. The nearest normal gives the last term, also at a tie.

Different cuts cannot have identical functions~\eqref{eq:probe}. Otherwise $B$ agrees modulo $2\pi$ by the phase dependence, and $A+B^2/2,C,D$ agree. Translating the two intervals by whole turns to align them gives the same $F$, by completing the square. The node multisets still differ since their sums differ by $2\pi$ times the difference of cut numbers modulo $8\pi$. Their union with maximum multiplicities would force five zeros. Choose five of these zeros. Applying Rolle twice gives three zeros of $F''=-1-C\cos x-D\sin x$ with multiplicity. A first harmonic plus a constant has at most two zeros on a half-open turn, so these three must include both endpoints of a full turn. To retain both endpoints after two applications of Rolle requires three copies of each among the five zeros, impossible.

\sub{Unbounded limits}
If the maximum absolute coefficient diverges, divide~\eqref{eq:scaled} by it and take a further limit. Since $B$ stays bounded the limit is a nontrivial function of the form $a+c\cos x+d\sin x$. It has at least four zeros counting multiplicities in a closed turn. On a half-open turn such a function has at most two zeros with multiplicity. Thus there must be a double zero at each endpoint, one turn apart. Only one cut can have this two-and-two split of four coalescing directions. If they converge to angle $x$ modulo a turn, this split fixes the lift sum to $4x+4\pi$ modulo $8\pi$. The limit is strictly negative elsewhere, by the sign between the middle nodes. At every other probe direction the scaled excess tends to $-\infty$, since $U-1,V=O(\ep)$ make the scaled radial excess $\lambda+A+C\cos t+D\sin t+O(1)$ and replacing radius by maximum support costs only $O(1)$ in these units.

\sub{A finite common list}
For two bounded limits, choose $\phi,\alpha$ giving different thresholds in~\eqref{eq:probe} and put $\lambda$ strictly between them. With one unbounded limit, take $\phi$ away from its doubled direction and choose $\lambda$ so that the bounded placement strictly excludes the probe. Each distinction survives a small change of all three probe parameters.

Enumerate a countable dense list of parameter triples. If no finite prefix works for all large $k$, choose failures on the first $n$ probes with $k\to\infty$, large enough to make those radii positive. Fix the two cut numbers on a subsequence and pass to the limits just analyzed. A strict separating test occurs at some finite index, a contradiction. For fixed $k$ perturb the resulting probes off the finitely many boundaries, preserving all strict distinctions.
\end{proof}

\subsection{Four distinct groups}\label{sec:split}
Reserve the probes of Lemma~\ref{lem:probes}. For the remaining $n=m-O(1)$ sites use $L=\min(n,k-1)$ distinct roots, with group sizes $r_i$ as equal as possible. We may assume $n\ge4$.

Replace root $Z_i$ by an ordered group of sites on a tiny convex circular arc through it. Concretely use
\[
  Z_i+v_i(\exp(\ii t)-1),\qquad |v_i|=1,\quad v_i\ \text{very close to } Z_i.
\]
The tangent is $d_i=\ii v_i$. Choose small generic tilts of these directions, then take all the $t$'s sufficiently close to zero in increasing order. The tilts avoid perpendicularity to the finitely many single-contact normals used below. All conclusions require only finitely many strict conditions for a fixed $k,m$.

For each quadruple of groups, take any of its four placements. Between the four contact positions, the other groups have constant labels on each intervening sector, alternating by Lemma~\ref{lem:roots}. For each selected group $i$, choose independently one of its $r_i-1$ interior gaps. The support equality is imposed at an auxiliary arc point in that gap. Since the four rows at the roots are independent, the new system gives a nearby placement. Near each contact only its chosen side matters. The sign varies strictly monotonically along that short arc because the normal has nonzero dot product with $d_i$. Unselected groups and the probes retain their labels by strictness.

There is one more choice per selected group. Make the group monochromatic with the color of the sector immediately \emph{after} its root in cyclic order. For this, take the auxiliary point just beyond the appropriate end of the arc, using the same continuity argument.

Forbid this last option whenever a cyclic neighbor among the $L$ groups is also selected. There are $O(L^3)$ quadruples with at least one adjacent pair and the loss is $O((\max r_i)^3)$ per quadruple. The total loss is $O(n^3)$. We recover the selected groups by taking every mixed group and every monochromatic group with a monochromatic predecessor of opposite color.
Indeed each selected monochromatic group has unselected neighbors. Two consecutive unselected groups have the same color. A selected monochromatic group takes its successor's color and differs from its predecessor. This reasoning is also valid if some sectors contain no other roots.

The probes distinguish the four placements once the quadruple is recovered. The selected cuts are then recovered from the labels in the groups. Writing $N_4$ for the number of four-site subsets in four distinct groups, this yields at least $4N_4-O(n^3)$ different traces.

\subsection{Two changes in one group}\label{sec:repeat}
We can also use a root $A$ twice together with two other roots $B,C$ in cyclic order. Every angle of such a triangle is at least $\pi/(k-1)>s$. The cycle part of Lemma~\ref{lem:triple} applies even though the entire root set is special. Indeed the three full-span interpolants give the unique anchors, with independent rows and no second vertex. On an open segment, any row dependence has coefficients summing to zero by evaluating at the placement. The translation columns give an affine dependence of the normals. Three distinct unit normals are affinely independent. With two equal normals, the corresponding rows differ, and three equal normals would imply collinearity. There are no collapse ends. Thus the segment argument applies. On each segment the three sides are distinct. At either anchor the four lifted side indices increase strictly over $k-1$ steps, so either incident choice at the vertex leaves three distinct sides.

\sub{Two ways to pass through a pair}
Use nodes $A,B,C,A$ with a full turn from first to last. Differentiating $G(x)=e^{-\ii hx}(Ue^{\ii x}+V)$ shows that the normal components of the mapped tangent $\ii A$ at the two incident sides equal $R'(x_j)-h\,\Ii G(x_j)$ for $j=1,4$. By Lemma~\ref{lem:roots} these are respectively positive and negative, using the endpoint values $-\tan s,\tan s$ of the imaginary part. These signs persist for a small tilt.

Along the cycle punctured at the $A$ anchor the physical outward normal at $A$ varies continuously, including at the two other anchors. Its scalar product with $d_A$ changes sign. At a zero the normal points along $v_A$, since $-v_A$ would exclude $B,C$ for small tilt.

Choose the tilt to avoid such a zero at another anchor or at a fourth-root contact. There are only finitely many forbidden directions. Indeed a fourth root cannot meet a vertex along the cycle. Its anchor with two members of the triple would then have an extra root contact, contradicting Lemma~\ref{lem:roots}. At a triple anchor the fourth root is also strictly off the boundary. Each additional side equation along a segment is affine. Even if it vanishes identically, an interval of actual contacts would have to continue to an anchor or reach a vertex. Both are excluded.

At tangency, a chord through two nearby auxiliary points of the $A$ arc fixes a nearby support line with the same outward choice. The other two support equations determine center along that line and scale continuously, by the distinct slopes in~\eqref{eq:slopes}. Only finitely many tangencies occur for a chosen tilt, since the orientation and three distinct assigned normals determine center and scale. The single cuts at $B,C$ can be made transverse simultaneously. Their physical normals differ from $v_A$ by grid angles, so avoid the finitely many corresponding pairwise tilt differences modulo $\pi$, in addition to the forbidden directions above. Choose all tilts before shrinking the arcs.

\sub{Counting the cuts}
Use auxiliary points in two different interior gaps of $A$ and one each of $B,C$. At the vertex pose solve the four rows nearby with negative slope at the earlier $A$ contact and positive slope at the later one. Each auxiliary point is strictly behind the other support by the slope signs. Exactly the middle block in $A$ is included. At the tangent pose the chord excludes exactly that middle block by strict curvature. In tangent and outward-normal coordinates the arc is a strictly concave graph above the chord between the contacts and below its extension outside them. In both cases $B,C$ are cut monotonically. Every other group stays monochromatic. Probe labels are immaterial here, so any probe ties can be removed while preserving these strict decisions. These traces identify the two-change group, the two single-change groups and all gaps, and are disjoint from the four-group family. Thus the yield is $2\binom{r_A-1}2(r_B-1)(r_C-1)$ per choice, or $2N_{211}-O(n^3)$ in total, with $N_{211}$ counting four-site subsets of multiplicities $2,1,1$.

\subsection{The lower estimate}
To justify the last error term, replacing $\binom{r_A}2 r_Br_C$ by $\binom{r_A-1}2(r_B-1)(r_C-1)$ costs $O((\max_i r_i)^3)$ for each of $O(L^3)$ choices. Since $\max_i r_i\le2n/L$, this is $O(n^3)$ uniformly.
For a uniform four-site subset, balanced group sizes give
\[
 \frac{N_4}{\binom n4}=1-\frac6L+O(L^{-2}+n^{-1}),\qquad
 \frac{N_{211}}{\binom n4}=\frac6L+O(L^{-2}+n^{-1}).
\]
Indeed replace sampling without replacement by independent draws at error $O(1/n)$. For masses $p_i=r_i/n$ the probability that a specified pair agrees is
$\sum p_i^2=1/L+O(L/n^2)$.
Two distinct specified agreements have probability at most $\max\{(\sum p_i^2)^2,\sum p_i^3\}=O(L^{-2})$. There are six possible pairs. Using all four-group choices alone would give a leading loss $24/L$. The two placements for each one-pair choice recover $12/L$. Since $L=\min(n,k-1)$ and $n=m-O(1)$, the two disjoint families give
\[
 \frac{\pi_k(m)}{\binom m4}\ \ge\ 4-\frac{12}{k}-O(k^{-2}+m^{-1}).
\]
For fixed $k\ge5$, the exact limiting proportions of four distinct groups and one repeated pair are $(L)_4/L^4$ and $6(L)_3/L^4$, where $(L)_j$ denotes a falling factorial. Hence
\[
 d_k\ \ge\ \frac{4(L)_4+12(L)_3}{L^4}
        =\frac{4(k-2)(k-3)}{(k-1)^2},\qquad L=k-1 .
\]
By Section~\ref{sec:density}, $R_k(m)\le d_k+O(m^{-1})\le4-12/(k+6534)+O(m^{-1})$, giving the matching upper estimate.
Increasing the absolute error constant covers $k=3,4$ and bounded $m$ too small for the construction. Only the probe count and error constants need be uniform. Locations, tilts and spacings may depend on $k,m$. This proves Theorem~\ref{th:growth}.\fin

\clearpage
\section{Exact small cases and a uniform lower bound}\label{sec:small}
Index sites starting at zero. In a mask $M$, bit $i$ equals one for inclusion of site $i$. The two small certificates below can be checked directly with integers. The supplement's \file{small.py} implements them.

\subsection{Equilateral triangles}
Use the six points $(X,Y/\sqrt3)$ given by the pairs
\[
 (2,1),\quad(0,4),\quad(-1,4),\quad(-2,0),\quad(-2,-3),\quad(1,-3).
\]
For multiplier $u+\ii\sqrt3\,v$ set $x=uX-vY$, $y=uY+3vX$ and take the three scores $2x,-x+y,-x-y$. Their Euclidean normals sum to zero and have equal length. For a nonempty mask put each threshold $1/2$ above the corresponding selected maximum. The threshold sum is positive since the scores at any one site sum to zero. Subtracting the mean gives a zero-sum triple, realized by a translation since the normals span the plane. Thus the three half-planes define an equilateral triangle. For the empty mask take $(u,v)=(1,0)$ and all thresholds $1/2$.

The following hexadecimal words have bit $M$ set when the indicated test strictly realizes nonempty mask $M$. To reproduce a bit, check that each omitted site exceeds at least one threshold. Their bitwise union has all bits from 1 through 63 set.
\[
\begin{array}{cc@{\qquad}cc}
 (u,v)&\text{hexadecimal word}&(u,v)&\text{hexadecimal word}\\
 (8,-3)&\mathtt{dd0f0003dd0fddde}&(4,-3)&\mathtt{b1b100bbb1b1f1fe}\\
 (2,1)&\mathtt{a301a3abf301f3fe}&(8,-5)&\mathtt{d1d100dfd1d1d1de}\\
 (4,-1)&\mathtt{dd0fdd0f1101ddde}&&
\end{array}
\]
\sub{Seven points are impossible}
Suppose a convex heptagon is shattered. Number its sites counterclockwise modulo seven. Use degrees and lift the angles so that $s_i$, the outward normal direction of edge $i\to i+1$, satisfies $s_{i+7}=s_i+360^\circ$. Put $\beta_i=s_i-s_{i-1}$. Let $b_i\in(s_{i-1},s_i)$ be the outward normal of chord $i-1\to i+1$.

For negatives $i,i+3,i+5$ each needs its own violated side. A half-plane cuts one consecutive block, and cutting out a singleton requires a normal strictly in its normal cone. Their disjoint cones fix the cyclic order, so the first two normals are $120^\circ$ apart. Thus $s_{i+2}-s_i<120^\circ$ for every $i$.

For negatives $i,i+1,i+4$, a side removing either member of the pair has all its maximizing vertices in the pair. Its normal therefore lies in $(s_{i-1},s_{i+1})$, including the possible tie at $s_i$. This arc has width below $120^\circ$. A single normal $m$ must exclude both. Comparing $i+1$ with $i-1$ and $i$ with $i+2$ gives $\sin(m-b_i)>0$ and $\sin(m-b_{i+1})<0$, so $b_i<m<b_{i+1}$ on this arc. The singleton normal $n$ belongs to $(s_{i+3},s_{i+4})$. Since $n-m$ is $120^\circ$ or $240^\circ$, we obtain the disjunction
\[
 b_{i+1}>s_{i+3}-120^\circ\quad\text{(late at $i+1$)},\qquad
 b_i<s_{i-3}+120^\circ\quad\text{(early at $i$)}.
\]
The conditions at the same index $j$ are incompatible since $s_{j+2}-s_{j-3}>240^\circ$. A single late index forces the next one to be late, so either all are early or all are late. 

\sub{The length contradiction}
Put $T_i=120^\circ-\beta_{i-2}-\beta_{i-1}>0$. Their sum is $120^\circ$, and $\beta_i=T_i+T_{i+3}+T_{i+5}$. Write $u_i=b_i-s_{i-1}$ and $r_i=s_i-b_i$. Projecting the two consecutive edge vectors on the chord normal gives $\ell_i/\ell_{i-1}=\sin u_i/\sin r_i$ for their lengths. Since $\sin x/\sin(\beta_i-x)$ increases strictly for $0<x<\beta_i$, we have
\[
\begin{aligned}
 \text{all early}\qquad u_i<T_i
   &\ \Longrightarrow\ \frac{\ell_i}{\ell_{i-1}}<
          \frac{\sin T_i}{\sin(T_{i+3}+T_{i+5})},\\
 \text{all late}\qquad r_i<T_{i+3}
   &\ \Longrightarrow\ \frac{\ell_{i-1}}{\ell_i}<
          \frac{\sin T_{i+3}}{\sin(T_i+T_{i+5})}.
\end{aligned}
\]
For $x,y>0$ and $x+y<120^\circ$, $\sin(x+y)>\sin((x+y)/2)\ge\sqrt{\sin x\sin y}$ by the double-angle identity and log concavity. In each case multiplication over all seven indices gives a left side of one and a right side strictly below one. This proves $\VC(\mathcal H_3)=6$.

\subsection{Squares and rectangles}
Bhaskar and Sukhar~\cite{bs} already state seven for arbitrarily oriented rectangles and describe the regular heptagon example. The impossibility of shattering eight sites appears as an exercise in 2009~\cite{cornell} and in a Hopcroft--Kannan draft~\cite{hk}. That draft also asks to rule out six for squares. JetfiRex~\cite{jet} gave a six-site counterexample. We exhibit seven and prove the rectangle upper bound.

\sub{Seven sites for squares}
Take the seven points in the first two rows and the ten directions in the third row, both lists indexed from zero.
\[
\begin{gathered}
 (964,-246),\ (505,880),\ (-105,1004),\ (-660,722),\\
 (-966,-235),\ (5,-953),\ (560,-757),\\[2pt]
 (1,3),\ (5,7),\ (3,4),\ (3,2),\ (2,1),\ (8,3),\ (3,1),\ (1,5),\ (1,4),\ (5,2).
\end{gathered}
\]
For masks $0$ through $127$ read one direction index per digit in row order.
\begin{center}
\ttfamily
00000000044403000359030004550300\\
03532323745423230354131304540303\\
00100000776488110161000007660000\\
00500020776488220051001000540000
\end{center}
An empty trace is immediate. For each other mask use the indicated $(a,b)$ and transform $(x,y)$ to $(ax+by,ay-bx)$, a similarity. Swap axes if necessary so the first selected span $[r,t]$ is at least as long as the second $[l,h]$, retaining the order at equality. Put $W=t-r$. Write $(U_i,V_i)$ for the resulting coordinates and set
\[
 q=\max\big(\{h-W\}\cup
 \{V_i+1/2:i\ \text{omitted},\ r\le U_i\le t,\ V_i<l\}\big).
\]
Use $[r,t]\times[q,q+W]$ expanded outward by $1/4$ on each side. Direct substitution gives clearance at least $1/4$ for every selected point, and a violation of at least $1/4$ for every omitted point. This also gives a positive side length when $W=0$.

\sub{A quarter-turn of four supports}
Suppose eight sites are shattered even by rectangles of arbitrary aspect ratio. Label the hull cyclically modulo eight. A vertex omitted with both neighbors retained must uniquely maximize some side normal, since a violated half-plane cuts a consecutive block. Strict witnesses can be rotated slightly away from all hull-edge normal directions.

Track the four maximizing vertices with multiplicities as four labeled orthogonal normals rotate through $\pi/2$ (compare rotating calipers~\cite{cal} and the alternation argument of Guo and Li~\cite{guo}). Their swept arcs partition a turn. Each edge gives one advance $i\to i+1$ when its normal is crossed. Simultaneous advances involve different normals and may be processed in any order, adding possible states while preserving all off-event witnesses.

Excluding all even sites forces support set $E=\{0,2,4,6\}$, and excluding all odd sites forces $O=\{1,3,5,7\}$. Start at $E$. On each leg $E$ to $O$ and $O$ to $E$ each normal must move at least once. There are just eight moves, so every normal moves once per leg.

All eight mixed triples $I_i=\{i,i+2,i+5\}$ consist of isolated sites, so each must be contained in some support set. Neither endpoint of a leg contains one. The first and last intermediate states contain at most one each, determined by the minority parity vertex. The middle state contains an adjacent pair since some moved entry precedes an unmoved entry. Only deletion of an endpoint of that pair can give an isolated triple. Thus each leg must cover four distinct triples.

Normalize a leg by rotating labels so its first move is $0\to1$. The state $\{1,2,4,6\}$ covers $I_4$. Moving 2 next repeats $I_4$, and moving 4 gives two disjoint adjacent pairs. Hence 6 moves next, giving $\{1,2,4,7\}$ and covering $I_7,I_2$. Moving 2 third would repeat $I_7$, so 4 moves and supplies $I_5$. The two legs must therefore cover translates of $\{2,4,5,7\}$ by offsets of opposite parity. Every odd residue modulo eight is a difference of two elements of this set. The translates intersect, precluding coverage of all eight triples. This proves the upper bound for rectangles and hence exact dimension seven for both classes.

\clearpage
\subsection{Seven sites for every larger side count}\label{sec:seven}
For each $k\ge4$ the following computer-assisted lower bound uses one sample. Each block lists placements in mask order from 0 to 127. The supplement includes both tables and the exact verifier.

\begin{figure}[ht]
\centering\includegraphics[width=.98\linewidth]{seven.pdf}
\caption{Four examples from the $k=4$ block of the all-$k$ certificate, which uses a different sample from the compact square test. Filled sites are inside. Bits start at site zero in counterclockwise order. Distant corners are clipped.}
\end{figure}

\sub{The finite range}
For each $4\le k<250$, \file{seven-finite.txt} gives seven rational points, followed by the 128 maps $z\mapsto a+\ii b+(u+\ii v)z$ into the polygon of apothem 1 with normal angles $2\pi j/k$. All coordinates and parameters are integers in units $10^{-15}$. The supplement's \file{seven.py} verifies distinct sites, nonzero multiplier and the sign of the maximum side excess. All $31{,}488$ poses have absolute clearance above $10^{-13}$ in the target coordinates.

The calculation uses $\pi/4=4\arctan(1/5)-\arctan(1/239)$ with alternating bounds. It encloses sine and cosine by outward rounding at scale $10^{36}$ through degree 60 on $[0,\pi]$. The remainder is at most $(22/7)^{61}/61!<10^{-36}$. For a direction error at most $E$ in each coordinate, the test error at $(x,y)$ is at most $E(|x|+|y|)$. All sign comparisons are integer or rational.

\sub{One table for all $k\ge250$}
Let $\uu(x)=(\cos x,\sin x)$, $\tau=2\pi^2/k^2$, and use the seven phases
\[
 \rho=(549,626,788,1013,526,1184,1365)/1000.
\]
Take site $i$ at unit direction $(2\pi/k)(j_i+\rho_i)$, with $j_i$ a nearest integer to $ki/7-\rho_i$. They are distinct since each angle differs from that of $v_i=\uu(2\pi i/7)$ by at most $\pi/k<\pi/7$. For each mask, take $\alpha,a,b,c$ in units $10^{-8}$ from \file{seven-tail.txt}. Use center $\tau(b,c)$, apothem $1+\tau a$ and normals at angles $2\pi(j+\alpha)/k$.

Put $d=\dist(\rho_i-\alpha,\ZZ)$, $B=|b|+|c|\le1/2$. The maximum excess divided by $\tau$ differs from $-d^2-a-(b,c)\cdot v_i$ by at most
\[
      7B/k+1/(4k^2).
\]
Before translation the maximum projection is $\cos(2\pi d/k)$. After subtracting the quadratic approximation and dividing by $\tau$, its remainder contributes at most $\pi^2/(48k^2)$. Translation changes the argument by at most $\tau B/(1-\tau B)$. Both old and new maximizing normals are within $2\pi/k+2\tau B\le7/k$ of $v_i$ in angle. Indeed, with $n_0,n_1$ maximizing before and after translation, respectively, the change of maximum divided by $\tau$ lies between $-(b,c)\cdot n_0$ and $-(b,c)\cdot n_1$. This handles ties and changes of maximizing side. The checker verifies $|a|<3$ and strict slack exceeding the displayed bound at $k=250$ by more than $3/10000$. The bound decreases thereafter and the apothem stays positive. Thus each $k\ge4$ admits a shattered seven-site set. This completes Theorem~\ref{th:vc}.\fin

\appendix
\section{A finite lower bound on a short arc}\label{sec:arc}
For an absolute $C_0$, whenever $m\ge8$ and $k\ge C_0m$,
\[
 \pi_k(m)\ \ge\
 4\binom{m-4}{4}+14\binom{m-4}{3}
 =4\binom m4-2\binom m3-O(m^2).
 \tag{A}
\]
Together with~\eqref{eq:upper} this leaves a gap of at most $2\binom m3+O(m^2)$. The argument establishes existence of the threshold $C_0$. This construction is independent of the repeated-group argument.

Use $n=m-3$ consecutive roots of order $k-1$ starting at $1$. Call the $n-1$ gaps between consecutive angles the interior gaps. We count labelings with four or three changes across these gaps. 

It suffices to work along every sequence with $m/k\to0$, since failure for arbitrarily large $k/m$ would produce a sequence of failures. Every selected gap midpoint tends to zero, irrespective of the relative spacings.

\sub{Parameters}
Keep the notation of Sections~\ref{sec:roots} and \ref{sec:probes}. Add probes $a,b,c$ of radius $1+\lambda\ep^2$ and angle $t$ nearest $\phi$ with $kt\equiv\pi p\pmod{2\pi}$. Put
$\lambda=\pi^2(w+p^2/2)-1+\cos\phi$.
\begin{center}
\begin{tabular}{@{}c c c c@{}}
\toprule
Probe & $\phi$ & $p$ & $w$\\
\midrule
$a$ & $\pi/6$ & $1$ & $-6/25$\\
$b$ & $3\pi/2$ & $1/5$ & $1/25$\\
$c$ & $\pi/2$ & $-3/5$ & $(3/5+1/\pi)/10$\\
\bottomrule
\end{tabular}
\end{center}
When the limiting coefficients have $A=1-\pi^2T$, $B=\pi z$, $C_{\rm trig}=-A$, $D=B$ and $|z|\le1$, formula~\eqref{eq:probe} divided by $\pi^2$ is
\begin{equation}\label{eq:signs}
 w+z(\sin\phi/\pi-p)+2\max(0,|z+p|-1)-T(1-\cos\phi).
\end{equation}
Here $C_{\rm trig}$ denotes the coefficient of $\cos x$ in $F$, to distinguish it from the absolute threshold $C_0$. Negative values signify inclusion.

\sub{Four changes}
Use the four selected gap midpoints as interpolation nodes, including each cyclic cut. The nodes themselves need not be grid sites. The sector test is exact on the sampled roots and gives the prescribed four changes. For cuts 0, 1, 3, boundedness follows from Section~\ref{sec:probes}, since there is no two-and-two split. The limiting zeros are respectively four at 0, three at 0 and one at $2\pi$, and three at 0 and one at $-2\pi$ after shifting the last list back a turn. The latter shift only rotates the target by a grid step. The equations for $F$ give $T=0$ and $z=0,-1,1$ respectively. Cut 2 forces two double endpoints, impossible for bounded coefficients since $F'(2\pi)-F'(0)=-2\pi$. All three probes are then inside by the unbounded case, since their limiting directions differ from zero.

Cuts 0 and 2 start inside on the arc and give probe sets $a,abc$. Cuts 1 and 3 start outside and give $\varnothing,b$. These are four distinct labelings per choice of gaps.
\subsection{Fourteen ways to realize three changes}\label{sec:arcnext}
Choose any three interior gap midpoints $x_1<x_2<x_3$. Use the scaled equation~\eqref{eq:scaled} to set the value to zero at three nodes, holding either $A$ or $B$ fixed. Each linear system below is invertible for sufficiently small $m/k$. Indeed divided differences at coalescing nodes converge to the derivative conditions indicated below. They have unique solutions for the three remaining coefficients, so the coefficients converge as well.

\sub{Three nearby nodes}
Use $x_1,x_2,x_3$ and fix $B=\pi z$, $0<|z|<1$. Then $F(0)=F'(0)=F''(0)=0$ gives $A=1$, $C_{\rm trig}=-1$, $D=B$. On the shrinking arc the grid normal at $hx$ maximizes at every sampled root, since the argument of $G$ divided by $\ep$ tends uniformly to $B$ strictly between $-\pi$ and $\pi$. The third derivative of the scaled function tends to $-B$ there, so by the interpolation remainder the initial excess has the sign of $B$ and switches exactly at the three gaps.

\sub{Two nearby nodes and one shifted by a turn}
Fix $A=1-\pi^2T$, $T>0$. First use $x_2,x_3,x_1+2\pi$. The limiting equations $F(0)=F'(0)=F(2\pi)=0$ give $C_{\rm trig}=-A$, $D=B=-\pi$. On the arc the support test is the maximum of the scaled functions at $x$ and $x+2\pi$. Indeed $\arg G(x)/\ep\to-\pi$, so only the two neighboring grid normals can maximize. The first test has strictly negative second derivative, tending to $-\pi^2T$, and is positive just between $x_2,x_3$. The other has derivative tending to $-2\pi$, and is positive on the portion of the arc before $x_1$. Hence the initial excess is positive and the three gaps give the only changes.

With $x_3-2\pi,x_1,x_2$ we obtain $D=B=\pi$. Now the first test is positive just between $x_1,x_2$. The shifted test has derivative tending to $2\pi$ and is positive after $x_3$. The initial excess is negative.

\clearpage
\sub{Checking the choices}
Substitution in~\eqref{eq:signs} gives the following strict signs, using $3.1415<\pi<3.1416$ and $1.732<\sqrt3<1.733$. Each row lists the included probes in parameter order.
\begin{center}
\small
\begin{tabular}{@{}l l l l@{}}
\toprule
First site & $z$ & $T$ & Probe sets\\
\midrule
Outside & $.02,.15,.52$ & $0$ & $a,\ ab,\ b$\\
Outside & $-1$ & $.10,.47,1.25,8$ & $\varnothing,\ c,\ bc,\ abc$\\
Inside & $-.02,-.16,-.43,-.82$ & $0$ & $a,\ ac,\ c,\ \varnothing$\\
Inside & $1$ & $.10,1.5,9$ & $b,\ bc,\ abc$\\
\bottomrule
\end{tabular}
\end{center}
All seven probe sets in each initial class are distinct. Thus the first label, three gaps and probe set recover all choices. There are $m-4$ interior gaps, so the counts for three and four changes give (A). The supplement's \file{signs.py} verifies the table by rational intervals.\fin

\pdfbookmark[1]{Reproducibility}{replay}
\section*{Reproducibility}
The accompanying supplement includes three standard-library Python programs. Run \file{small.py} for the printed certificates, \file{seven.py} for both all-$k$ tables, and \file{signs.py} for the appendix. No search is needed. The upper bounds and Theorem~\ref{th:growth} have analytic proofs.
\pdfbookmark[1]{Contributions and scope}{contributions}
\section*{Contributions and scope}
Joshua Wicoff, Independent Researcher, commissioned the study, selected the question and directed the research and review. OpenAI GPT models developed the arguments, code and certificates, performed the computational checks and further mathematical reviews, and prepared this manuscript. Independent human review is pending. \href{https://joshuawicoff.com/regular-polygon-vc/}{Sources and checks}. \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

The comparison with earlier work is incomplete. The course notes~\cite{bs} include sketches, and the exercises~\cite{cornell,hk} state problems. These sources leave open the extent to which the proofs here were known. The two older papers on localization and object recognition~\cite{bl,lb} were identified bibliographically but their full texts were not verified. No priority claim is made.

\begingroup
\small
\pdfbookmark[1]{References}{bibliography}

\endgroup

\end{document}